\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,array,longtable}
\ifdefined\pdfgentounicode
  \input{glyphtounicode}\pdfgentounicode=1
\fi
\usepackage{aimr-frontmatter}
\newcommand{\PaperAssuranceStatus}[1]{%
  \par\noindent\textbf{Assurance status.} #1\par\medskip}
\usepackage[margin=1in]{geometry}
\usepackage{microtype}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\usepackage{enumitem,needspace}
\setlist{nosep,topsep=4pt}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\F}{\mathbb F_2}
\newcommand{\Z}{\mathbb Z}

\newcommand{\PP}{\mathcal P}
\DeclareMathOperator{\Rad}{Rad}
\DeclareMathOperator{\rank}{rank}

\PaperTitle{Rank reduction for quartic Boolean Hessian systems with variable twins}
\PaperAuthors{Robert Barritz}
\PaperPublicVersion{1}
\PaperEditionDate{28 October 2026}
\hypersetup{pdftitle={Rank reduction for quartic Boolean Hessian systems with variable twins},pdfauthor={Robert Barritz},pdfsubject={Preprint; Version 1; edition date 28 October 2026; candidate results under AIM-R v2.6 Accepted}}
\begin{document}
\PaperTitleBlock
\begin{abstract}
We study Boolean set functions whose discrete Hessian triangles never
contain exactly two ones. Suppose the function has algebraic degree at
most four and, after removal of an affine output term, is invariant under
exchanging two coordinates. Write its twin normal form as
$F=u+(a+b)D+abC$, with $D$ nonconstant. Every connected system in this
class has an integer full flag-incidence lift when the alternating
quadratic coefficient matrix of $C$ has rank different from two.
Low-degree annihilator identities force rigidity and analytic isolation
in the higher-rank cases; one symmetric nine-coordinate subcase is
identified by a finite classification. In the remaining rank-six case,
a nonzero regular derivative forces analytic isolation on nine
coordinates; otherwise a persistent original-coordinate core and
a finite classification force isolation on eight coordinates. At rank four, persistent cores and
finite exclusions force isolation on six or seven coordinates.
Affine twin Hessians reduce to cubic, small,
collapsed or matroid-controlled components. Explicit integer potentials
and previously obtained lifting results complete the argument. Rank two
admits unbounded connected liftable families and remains unresolved, as
does the existence of twins at arbitrary size.
\end{abstract}
\PaperAssuranceStatus{The principal results are candidates under AIM-R
v2.6 Accepted~\cite{AIMR}. The established-status threshold has not been
met. The argument combines analytic proofs with four retained finite
certificate premises and the certificate-backed through-seven and
analytic cubic results of a candidate-status self-archived
preprint~\cite{RES1};
there is no complete mechanical verification or qualified human
examination of the general proof.}

\section{A rank-two boundary}
Let $E$ be a finite set, and identify a subset with its zero-one
indicator vector. All Boolean polynomials below are algebraic normal
forms over $\F$; integer potentials are explicitly distinguished.
For $U\subseteq E$ and distinct $i,j\notin U$, write
\[
 H_F(U;i,j)=F(Uij)+F(Ui)+F(Uj)+F(U),
\]
where $Ui=U\cup\{i\}$ and $Uij=U\cup\{i,j\}$. We call $F$ a
\emph{reciprocal erasure system} (RES) when every available triangle has
Hessian vector in
\[
 \PP=\{000,100,010,001,111\}.
\]
Here a triangle means three distinct directions $i,j,k\notin U$ at
one common base $U$, with vector
$(H_F(U;i,j),H_F(U;i,k),H_F(U;j,k))$.
Thus exactly two ones are forbidden. Equivalently, $\PP$ is the set
of zero-one triples whose ordinary integer minimum repeats. RES therefore
puts the local Ultra pattern on the Boolean Hessian field, read as
zero-one integers. Lifting asks for an integrable integer Hessian field
with those parities and repeated minima. It need not keep each Hessian
in $\{0,1\}$; repeated integer minima alone do not force RES, as the
parity pattern of $(1,1,2)$ shows.

An integer \emph{full flag-incidence lift} is a function $G:2^E\to\Z$
with $G\equiv F\pmod2$ such that
\begin{equation}\label{eq:full}
 \min_{i\in J\setminus I}\{G(I+i)+G(J-i)\}
 \quad\hbox{is attained at least twice}
\end{equation}
for all $I,J\subseteq E$ with $|I|+2\le |J|$. The sets $I,J$ vary
independently and may overlap or be nonnested. No sign, height bound or
polynomial-degree ansatz is imposed on $G$.

Two coordinates $a,b$ are \emph{transposition twins} if their exchange
preserves all nonaffine coefficients. Removing an affine output term
then puts a degree-at-most-four function into the form
\begin{equation}\label{eq:twin}
 F=u(W)+(a+b)D(W)+abC(W),\qquad E=W\sqcup\{a,b\},
\end{equation}
where $\deg u\le4,\deg D\le3,\deg C\le2$. We call the pair
\emph{variable} when $D$ is nonconstant. In particular, $C$ itself
is allowed to be affine or constant. The interaction graph has vertex
set $E$ and joins coordinates occurring together in any nonlinear ANF
monomial. Connectedness always refers to this graph; when $|E|\ge2$,
every coordinate of a connected system occurs in a nonlinear monomial.

Let $B_C$ be the alternating matrix of quadratic coefficients of $C$.
Its rank is the \emph{polar twin rank}. It is not the rank of the
bottom quadratic graph of $F$.

\begin{theorem}[Lifting outside polar twin rank two]\label{thm:main}
Let $F$ be a connected RES of degree at most four with a variable
transposition-twin pair in the form \eqref{eq:twin}. If
$\rank B_C\ne2$, then $F$ has an integer full flag-incidence lift.
\end{theorem}

The proof gives structural information as well as existence. At rank
at least eight the twin component is symmetric. At rank six it is
isolated on eight or nine coordinates; one eight-coordinate type is
nonsymmetric. Nine-coordinate isolation is analytic; in one such
subcase, symmetry is then identified by the complete-nine classification.
The eight-coordinate classification is used with full activity and
fixed-slice uniqueness to exclude attachments. At rank four the finite
exclusions isolate a six- or seven-coordinate component.
Rank zero reduces to cubic, small, collapsed or uniformly odd-pair
components. A separated outside RES is not silently asserted liftable;
the connected hypothesis is what turns component isolation into the
stated conclusion.

\subsection{A nonsymmetric core}
Partition eight coordinates into pairs $P_0=\{a,b\},P_1,P_2,P_3$.
Put $Y_i=\prod_{x\in P_i}x$ and $L_i=\sum_{x\in P_i}x$, over $\F$.
The exceptional core is
\begin{equation}\label{eq:spike}
 F_\ast=\sum_{i=0}^3Y_i+\sum_{0\le i<j\le3}Y_iY_j
                      +\prod_{i=0}^3L_i.
\end{equation}
Its twin coefficients are
$C=1+Y_1+Y_2+Y_3$ and $D=L_1L_2L_3$.
Thus $B_C$ has rank six, while the bottom quadratic graph of $F_\ast$
is a matching. If $t$ counts full pairs in a selected set and $k$
counts singly occupied pairs, a lift is
\begin{equation}\label{eq:spikelift}
 G_\ast=t+\binom t2+\mathbf1_{\{k=4\}}.
\end{equation}
For example, one point from every pair gives $(t,k,G_\ast)=(0,4,1)$;
two full pairs give $(2,0,3)$; three full pairs give $(3,0,6)$.
The parity in \eqref{eq:spike} counts exactly the same terms.
The local integer proof is given in Proposition~\ref{prop:spikelift}.
The substantive all-size assertion is that the rank-six argument forces
an arbitrary connected system in its nonrigid branch to isolate this
kind of core or a symmetric one.

\subsection{Context and proof plan}
In standard terms, \eqref{eq:full} is the family of tropical
incidence--Pl\"ucker relations of Brandt, Eur and Zhang~\cite[Definition
4.2.1]{BEZ}, over all ranks: take $r=|I|+1$ and $s=|J|-1$.
An integer lift is thus an integer height representative in the
full-support full flag Dressian, with prescribed coordinate parities.
Parity attaches to these representatives, before quotienting by the
constant allowed at each rank.

There is also an equivalent formulation proved in~\cite{RES1}:
$F$ has an integer full lift if and only if it is the parity of an
integer gross-substitutes, or $M^\natural$-concave, set function.
Here set functions are unrestricted: neither monotonicity nor
$v(\varnothing)=0$ is imposed. From a lift $G$, choose a sufficiently
large even integer $L$ so that
$v(S)=-G(S)-L\binom{|S|}{2}$ is submodular. Its Ultra comparisons are
unchanged, and submodular Ultra valuations are gross
substitutes~\cite[Theorem 3 and Definition 8]{Lehmann}.
Conversely, negate an integer gross-substitutes valuation and use
Proposition~\ref{prop:localfull}. Both operations preserve parity.
If zero normalization is required, this parity formulation requires
$F(\varnothing)=0$. These identifications place the question in existing
theories; neither supplies parity-constrained existence by itself.

The ambient exchange theory is established. We use Lehmann's
Ultra/Exchange equivalence~\cite{Lehmann}, with the sign change $v=-G$,
to pass from local integer Hessian comparisons to \eqref{eq:full}.
Symmetric valuations are already ultra~\cite[Section 9.1]{Lehmann}.
Compatible-sum and integrability questions for substitutes are studied
by Balkanski and Paes Leme~\cite[Theorem 14; Section 5.2, Lemmas 16--17 and
Corollary 18; Appendix D]{BPL}. These frameworks and elementary
Boolean quadratic algebra are not claimed as new here.

The first RES candidate-status preprint~\cite{RES1} proves a smallest
eight-point obstruction and all-size cubic lifting. The second~\cite{RES2} gives a
positive-ANF lift when the quadratic part vanishes. Here the extra
content is the rigidity and original-coordinate isolation mechanism
for a quadratic twin Hessian. Neither rank-two lifting, an all-size
existence-of-twins theorem nor unrestricted quartic lifting is proved.
The twin hypothesis is a structural entry point: symmetry within a
block naturally supplies transposition twins, and a variable pair exposes
the quadratic control $C$ in \eqref{eq:twin}. It is not a genericity
assumption. Arbitrary-size existence of variable twins in quartic RES
remains open; the theorem concerns systems already equipped with one.

Section~\ref{sec:algebra} derives the common annihilator identities.
Section~\ref{sec:rigidity} treats rigid derivatives.
Section~\ref{sec:cores} explains two finite-to-universal core arguments.
Section~\ref{sec:affine} treats affine twin Hessians and assembles
Theorem~\ref{thm:main}. Mathematical Appendices~\ref{app:controls}--%
\ref{app:affine} supply the auxiliary control and finite arguments.
The four finite premises are stated with exact domains in
Appendix~\ref{app:finite}; their proof traces and existing verification
records are retained in the support.

\section{Original coordinates and lifting tools}\label{sec:tools}
For $A\subseteq E$, write
$E_j(A)=\sum_{T\subseteq A,\ |T|=j}\prod_{t\in T}x_t$.
Over the integers this evaluates to $\binom{|S\cap A|}{j}$;
over $\F$ it is its parity.
For a Boolean function $f$, the derivative $\Delta_i f$ is
$f|_{i=0}+f|_{i=1}$, viewed as a function of the remaining coordinates.
It commutes with all other Boolean derivatives. For an integer
potential the ordinary Hessian is
\[
 h_G(U;i,j)=G(Uij)+G(U)-G(Ui)-G(Uj).
\]
The two conventions must not be interchanged.

\begin{proposition}[Local-to-full bridge]\label{prop:localfull}
A finite real set function satisfies every relation \eqref{eq:full}
if and only if, at every context and available triple, its three
ordinary Hessians have a repeated minimum.
\end{proposition}
\begin{proof}
The full relations contain the local rows $I=U,J=Uijk$. Each term
of that row is its opposite-pair Hessian plus the common quantity
$G(Ui)+G(Uj)+G(Uk)-G(U)$, proving one direction.
For the converse, $v=-G$ satisfies Lehmann's Ultra condition.
The Ultra/Exchange equivalence~\cite[Theorem 2]{Lehmann} gives: if
$|A|\le |B|$ and $a\in A\setminus B$, some $b\in B\setminus A$ has
\[
 G(A)+G(B)\ge G(A-a+b)+G(B-b+a).
\]
For any term of \eqref{eq:full}, take $A=I+a,B=J-a$.
The size hypothesis gives $|A|\le|B|$, and
$B\setminus A=J\setminus(I+a)$. The exchange supplies a different
term no larger than the chosen term. No term can be the unique minimum.
The source concerns arbitrary finite real set functions; monotonicity
or zero normalization is not needed.
\end{proof}

An affine Boolean output function can be restored by any integer
affine representative. It adds no pair Hessian and adds the same
quantity to every term of a full row. Actual coordinate restrictions
preserve RES, degree bounds and full lifts. We do not use arbitrary
linear changes of the input cube as RES equivalences.

\begin{proposition}[Imported candidate lifting results]\label{prop:imports}
Every RES on at most seven coordinates, and every RES of Boolean
degree at most three on any finite ground set, has an integer full lift.
\end{proposition}
These are the certificate-backed through-seven and analytic cubic
results of the self-archived candidate-status preprint~\cite{RES1}.
Through-seven lifting supplies the final step of Theorem~\ref{thm:rank4}
and the small components in Appendix~\ref{app:affine}. Cubic lifting
supplies that appendix's cubic and AND-collapsed components and the
calibration families of Section~\ref{sec:affine}. Neither imported proof
or computation is reverified here; their earlier evidence scopes remain
distinct from the present reductions.

\begin{proposition}[Two-count potential]\label{prop:twocount}
Let a Boolean truth table $\phi$ be invariant under permutations within
two coordinate classes $A,B$, one possibly empty. If
$s=|S\cap A|,t=|S\cap B|$, then
\[
 \phi(s,t)+6\left\{\binom s2+\binom t2\right\}
                 +2\binom{s+t}{2}
\]
is an integer full lift. No RES assumption is required for this statement.
\end{proposition}
\begin{proof}
This is the two-count potential of~\cite{RES1}. An ordinary Hessian of
a zero-one table lies in $[-2,2]$. Same-class Hessians after the
correction lie in $[6,10]$, whereas cross-class Hessians lie in $[0,4]$.
On a mixed triangle the two cross Hessians agree and are smaller.
On a one-class triangle all three agree. All local minima repeat,
and Proposition~\ref{prop:localfull} applies.
\end{proof}

An integer cardinality function by itself has equal terms in every
full row. For disjoint components, sufficient even $E_2$ curvature
makes each internal Hessian nonnegative without changing parity or
local comparisons. The sum then has repeated local minima, since
cross-component Hessians vanish. This observation is used only when
all component lifts in question are already known.

For \eqref{eq:twin}, the Hessian on $a,b$ is the Boolean function $C$.
At an original triangle $(a,b,c)$ its other two entries agree, giving
\begin{equation}\label{eq:annidentity}
 (1+C|_{c=0})P_c=0,\qquad P_c=\Delta_cD.
\end{equation}
Indeed, if $P_c=1$, the vector $(C|_{c=0},P_c,P_c)$ requires
$C|_{c=0}=1$. This elementary identity is the common starting point.

Write the polar form of a quadratic $Q$ as $B_Q$. For
$r\in\Rad(B_Q)$, polarization gives
$Q(x+r)+Q(x)=Q(r)+Q(0)$. Thus
\[
 \rho_Q(r)=Q(r)+Q(0)
\]
is an intrinsic linear character of the radical. This is the standard
characteristic-two quadratic-form construction: after subtracting $Q(0)$,
the polar identity makes the restriction to the polar radical additive,
and over $\F$ additive means linear~\cite[Chapter II, Section 7]{EKM}.
For example,
$Q=x_1x_2+x_1x_3+x_2x_3+x_4x_5$ has no original linear terms, but
$r=(1,1,1,0,0)$ is radical and $\rho_Q(r)=1$.

\section{Quadratic annihilators and original restrictions}\label{sec:algebra}
All identities in this section are in the Boolean function algebra,
where $x_i^2=x_i$. Affine coordinate changes preserve its degree
filtration. They are used only to prove algebraic identities, whose
conclusions are then returned to the original RES coordinates.
An annihilator of a Boolean function $f$ is a function $P$ with
$fP=0$, in the terminology used for algebraic immunity~\cite[Section
4.1.6 of the corrected author chapter]{Carlet}. The next two lemmas are elementary computations of
the annihilators of $1+Q$ in degree at most two.

\begin{lemma}[Rigidity at rank at least six]\label{lem:ann6}
If $\deg Q,\deg P\le2$ and $\rank B_Q\ge6$, then
$(1+Q)P=0$ implies $P=0$ or $P=Q$.
\end{lemma}
\begin{proof}
Put the quadratic top part into symplectic form
$q_2=\sum_{i=1}^r x_iy_i$, where $r\ge3$, with any remaining
coordinates radical. The degree-four part of the identity says
$q_2\wedge p_2=0$, since a repeated Boolean factor lowers degree.
Any degree-two monomial of $p_2$ other than a full pair $x_iy_i$
meets at most two hyperbolic pairs. Choose a third pair disjoint
from it. Their union has exactly one full pair, so its degree-four
coefficient recovers just that monomial's coefficient, which vanishes.
This also covers monomials using radical variables.

Consequently $p_2=\sum t_ix_iy_i$. The coefficient on
$x_iy_ix_jy_j$ is $t_i+t_j$, so all $t_i$ agree.
Subtracting that common multiple of $Q$ leaves an annihilator
$R$ of degree at most one, because $Q(1+Q)=0$.
A linear monomial of $R$ can likewise be multiplied by a full
hyperbolic pair avoiding it; the resulting cubic coefficient
uniquely recovers its coefficient. Hence $R$ is constant.
A nonzero constant cannot annihilate the nonconstant function $1+Q$.
Thus $R=0$, proving the alternatives.
\end{proof}

\begin{lemma}[Rank-four alternatives]\label{lem:ann4}
For a quadratic $Q$ of polar rank four put
$K_Q=\{P:\deg P\le2,\ (1+Q)P=0\}$.
If $\rho_Q\ne0$, then $K_Q=\langle Q\rangle$.
If $\rho_Q=0$, an affine normalization of its nondegenerate
four-dimensional core gives $Q=xy+zt+\delta$ with dummy radical
variables. For $\delta=0$ the kernel is $\langle Q\rangle$.
For $\delta=1$ it has basis
\begin{equation}\label{eq:ann4basis}
 Q,\ (1+x)(1+z),\ (1+x)(1+t),\
 (1+y)(1+z),\ (1+y)(1+t).
\end{equation}
In both zero-character cases every kernel element is independent of
dummy variables. The core one-set sizes are six for $\delta=0$ and
ten for $\delta=1$.
\end{lemma}
\begin{proof}
Write $q=xy+zt$. Its quartic coefficient forces the coefficients of
$xy$ and $zt$ in $P$ to agree. Subtract that common multiple of $Q$.
The remainder is
\[
 R=p\,xz+q_1xt+r\,yz+s\,yt+Ax+By+Cz+Dt+E.
\]
For $\delta=0$, the cross-quadratic coefficients of $(1+q)R$
are $p,q_1,r,s$, and then the linear and constant coefficients
are $A,B,C,D,E$. They all vanish.
For $\delta=1$ the equation is $qR=0$. Its coefficients give exactly
\[
 A=p+q_1,\quad B=r+s,\quad C=p+r,\quad D=q_1+s,\quad
 E=p+q_1+r+s.
\]
The four free parameters give the four products in
\eqref{eq:ann4basis}. Their distinct quadratic leading terms and
the paired leading part of $Q$ prove independence.

Fixing dummy variables gives the same core formula. Its independent
quadratic coefficients cannot depend on a dummy variable under the
degree-two bound, so no additional kernel elements arise.
If $\rho_Q\ne0$, normalize $Q=q+w$ with $w$ a radical coordinate
and the others dummy. Write $P=A+wB$ with $\deg A\le2,\deg B\le1$.
At $w=0$, the preceding case gives $A=\alpha q$.
At $w=1$, the equation becomes $q(B+\alpha)=0$.
A rank-four quadratic has no nonzero affine annihilator: its
degree-three top part kills each linear coefficient, and its
nonzero quadratic part kills the constant. Hence $B=\alpha$
and $P=\alpha Q$. Direct counting on the four core variables
gives the stated six and ten one-points.
\end{proof}

\begin{lemma}[Rank loss in an original hyperplane]\label{lem:rankloss}
Deleting one row and column of an alternating matrix lowers rank
by at most two. If its rank is six, with radical $R$, restriction
to $x_c=0$ has rank four exactly when the original coordinate
functional $x_c$ lies in $\operatorname{Ann}(R)=\operatorname{row}(B)$.
There are at most six such coordinate functionals.
\end{lemma}
\begin{proof}
The deleted row and column have total matrix rank at most two.
If $x_c$ is nonzero on $R$, choose $r\in R$ with $x_c(r)=1$.
Then the full space is $\ker x_c\oplus\langle r\rangle$, and the
form restricted to the hyperplane still has rank six.
If $x_c$ vanishes on $R$, the hyperplane contains $R$; its image
in the six-dimensional symplectic quotient is a hyperplane with
one-dimensional radical, hence restricted rank four.
Distinct original coordinate functionals are linearly independent,
and the row space has dimension six.
\end{proof}

\begin{lemma}[Integrating rigid derivatives]\label{lem:rigidintegrate}
Suppose $D$ is nonconstant, $\rank B_C\ge6$, and every original
$c$ satisfies $P_c=0$ or $P_c=C|_{c=0}$.
There is a nonempty active set $A$ such that, up to a constant in $D$,
\begin{equation}\label{eq:rigidCD}
 C=\gamma+\lambda E_1(A)+E_2(A),\qquad
 D=\gamma E_1(A)+\lambda E_2(A)+E_3(A).
\end{equation}
All other coordinates are absent from $C,D$.
\end{lemma}
\begin{proof}
Call $c$ active if $P_c\ne0$. For active $c$ and inactive $e$,
commutation gives $\Delta_eC|_{c=0}=0$, killing the linear
coefficient at $e$ and every edge at $e$ except possibly $ec$.
One active coordinate would leave a quadratic star, of rank at
most two. Two active coordinates kill those remaining inactive
edges as well.
For active $c,e$, commutation equates their linear coefficients
and their quadratic neighbours away from $c,e$. Two active
coordinates again have rank at most two. With at least three,
all edges inside $A$ have one common coefficient, which must be
one. The common linear coefficient is $\lambda$.
Integrating the derivatives gives \eqref{eq:rigidCD}; its constant
is removed by an affine $(a+b)$ term. All comparisons use the
original ANF coefficients.
\end{proof}

\section{Rigid derivatives force symmetry}\label{sec:rigidity}
\begin{theorem}[High polar rank]\label{thm:high}
If the variable-twin system \eqref{eq:twin} has $\rank B_C\ge8$,
then, after an affine output gauge, its twin component is
\begin{equation}\label{eq:highcomponent}
 \gamma E_2(T)+\lambda E_3(T)+E_4(T),\qquad
 T=A\cup\{a,b\},\quad |A|\ge8.
\end{equation}
It is isolated from all remaining nonlinear interactions and has an
integer full lift.
\end{theorem}
\begin{proof}
Every original restriction $C|_{c=0}$ has rank at least six.
Equations~\eqref{eq:annidentity} and Lemma~\ref{lem:ann6} give the
rigid derivative choices. Lemma~\ref{lem:rigidintegrate} gives
\eqref{eq:rigidCD}. The matrix of $E_2$ on $m$ variables is $J+I$:
its rank is $m$ for even $m$ and $m-1$ for odd $m$. Hence $|A|\ge8$.

For distinct $c,e\in A$, put
$Q_{ce}=\gamma+\lambda E_1(A-c-e)+E_2(A-c-e)$.
At the original triangle $(a,c,e)$ with $b=0$, the first two
entries equal $Q_{ce}$. Thus
$Q_{ce}(1+H_u(c,e))=0$.
The quadratic rank on $|A|-2\ge6$ variables is at least six.
Applying Lemma~\ref{lem:ann6} to $1+Q_{ce}$ gives
\begin{equation}\label{eq:oldchoices}
 H_u(c,e)=1\quad\hbox{or}\quad H_u(c,e)=Q_{ce}.
\end{equation}
These are identities including every outside coordinate.
For pairs sharing a point, commutation of third derivatives makes the
choices agree: the derivative of $Q_{ce}$ in another active variable is
$\lambda+E_1$ on at least five variables and is nonzero.
Pair connectivity then makes one choice common to all active pairs.

The identities are outside-independent, so $u$ has no monomial
with two active coordinates and an outside coordinate. Consequently
$H_u(c,z)$, for $c\in A,z\notin A$, is independent of all active
coordinates. Its triangle $(a,c,z)$ is $(C|_{c=0},0,H_u(c,z))$.
The first entry is nonconstant on active coordinates and takes value
one at some active assignment independently of the outside assignment.
RES forces $H_u(c,z)=0$. Thus $u$ genuinely separates.

It remains to exclude the common choice $H_u=1$.
At a base containing $b$ and $k$ active coordinates, the triangle
$(a,c,e)$ has entries
\[
 (Q+L,Q+L,1+L),\qquad
 L=\lambda+k,\quad Q=\gamma+\lambda k+\binom k2
 \quad\text{in }\F.
\]
When $L=1$, RES requires $Q=1$. For $\lambda=0$ use $k=1,3$;
for $\lambda=1$ use $k=0,2$. In either case the two $Q$ values
are opposite, a contradiction. These bases exist.
The other choice integrates to
$u_A=\gamma E_2(A)+\lambda E_3(A)+E_4(A)$ up to affine terms.
Combining it with \eqref{eq:rigidCD} gives \eqref{eq:highcomponent}.
Reading that symmetric polynomial over the integers gives a potential
depending only on selected cardinality; all terms in each full row
are equal.
\end{proof}

\begin{theorem}[Rank six with nonzero intrinsic character]\label{thm:rank6nonzero}
If $\rank B_C=6$ and $\rho_C\ne0$, the twin component is isolated on
nine coordinates and has an integer full lift.
\end{theorem}
\begin{proof}
An original coordinate restriction has rank six or four. In the
rank-four case its hyperplane contains the whole original radical,
on which the restricted intrinsic character is still nonzero.
Lemmas~\ref{lem:ann6} and \ref{lem:ann4} therefore give rigid
choices at every coordinate. Equation~\eqref{eq:rigidCD} follows.
Rank six makes $|A|=6$ or seven. In the six-coordinate case every
radical direction is outside $A$ and has zero character, impossible.
For seven active coordinates the active radical is the all-one vector,
with character $\binom72+7\lambda=1+\lambda$.
Thus $\lambda=0$, and
\[
 C=\gamma+E_2(A),\qquad D=\gamma E_1(A)+E_3(A).
\]

For $c,e\in A$, let $Q_{ce}=\gamma+E_2(A-c-e)$, on five variables.
Again $1+H_u(c,e)$ belongs to $K_{1+Q_{ce}}$.
This rank-four quadratic has zero character on its active radical,
since $\binom52=0$ modulo two. In both core types of
Lemma~\ref{lem:ann4}, every annihilator is independent of all dummy
variables. The normalization can be confined to the five active
variables, leaving every outside variable dummy. Hence every
$H_u(c,e)$ is outside-independent.
As in Theorem~\ref{thm:high}, no $u$ monomial uses two active and
an outside coordinate; the triangle $(a,c,z)$ then kills all mixed
$u$-Hessians. The nine-coordinate component is isolated.

If $\gamma=1$, the quadratic coefficients of $ab,ac,bc$ are one.
The empty-base triangle $(a,c,e)$ forces every old quadratic
coefficient $ce$ to be one as well. The component therefore has
a complete quadratic graph on nine points, and
Proposition~\ref{prop:complete-nine} supplies its lift.
The list in Proposition~\ref{finite:c9} also identifies this component.
Its symmetric forms have
$C=1+\alpha E_1(A)+\beta E_2(A)$, so $C=1+E_2(A)$ forces
$(\alpha,\beta)=(0,1)$.
A star centred at $z\in A$ instead gives
$C=1+\alpha z+\beta zE_1(A-z)$, whose quadratic polar rank is
at most two. A star centred at $a$ or $b$ violates the prescribed
twin transposition: a supported cubic or quartic through that centre
and old coordinates has no exchanged counterpart.
Thus the component is exactly $E_2(T)+E_4(T)$ on
$T=A\cup\{a,b\}$. Its symmetry in this subcase uses the finite
classification; the preceding nine-coordinate isolation is analytic.

If $\gamma=0$, $Q_{ce}=E_2$ on five variables has twenty one-points;
its complement has twelve. Factoring its one-dimensional dummy
radical leaves a rank-four core with six one-points. Here the radical
direction is the all-one vector on the five active coordinates, not an
original coordinate. Lemma~\ref{lem:ann4} uses dummy coordinates only
in an affine normal frame. Dummy independence gives invariance under
that original translation; the kernel alternatives return to the
original frame as Boolean-function identities.
The rigid case of Lemma~\ref{lem:ann4} yields
$H_u(c,e)=1$ or $Q_{ce}$. Commutation makes the choices common.
The constant choice fails at a base containing $b$ and one other
active coordinate, where the triangle is $(1,1,0)$.
Consequently $u_A=E_4(A)$, and the component is $E_4(A+a+b)$.
Its cardinality potential is a full lift.
\end{proof}

\subsection{A regular derivative at rank six}
Assume for the rest of this subsection that $\rank B_C=6$ and $\rho_C=0$.
Let
\[
 K=\{i:x_i\in\operatorname{row}(B_C)\}.
\]
These are the exceptional original coordinates of
Lemma~\ref{lem:rankloss}; $|K|\le6$. Call all others regular.

\begin{lemma}[Regular-derivative dichotomy]\label{lem:regular}
If some regular $i$ has $\Delta_iD\ne0$, a symmetric nine-coordinate
component
\[
 \gamma E_2+E_3+E_4
\]
is isolated. Otherwise $D$ depends only on $K$.
\end{lemma}
\begin{proof}
For regular $i$, put $P_i=\alpha_iC|_{i=0}$ by
Lemma~\ref{lem:ann6}, where $\alpha_i$ is a bit.
If $r\in\Rad(B_C)$ has $r_i=0$, then $r$ is a zero-character
radical direction of $C|_{i=0}$. Lemma~\ref{lem:ann4}, or the
rigid higher-rank case, shows that $P_i$ is invariant under this
translation. For exceptional $i$, every radical vector has $r_i=0$, since its
coordinate functional lies in $\operatorname{row}(B_C)$. The same
translation-invariance observation therefore applies to every such $r$.
The direction $r$ need not be an original coordinate: dummy-variable
independence in a normal frame is used here as $P_i(x+r)=P_i(x)$
in the original frame. Only zero-character translations are being used;
no affine invariance of RES is assumed.

Let $T_{ijk}$ be the alternating cubic coefficient tensor of $D$.
Explicitly, write $b_{ij}=(B_C)_{ij}$, let $e_i$ be the coordinate
basis vector, and set $T(e_i,e_j,e_k)=T_{ijk}$ for distinct indices,
extending trilinearly with repeated-index values zero.
For regular $i$, $T_{ijk}=\alpha_i b_{jk}$ when the indices are distinct.
Translation invariance gives $T(r,e_i,e_j)=0$ if $r_i=0$.
For regular $i$ with $r_i=1$, expand the contraction using the
coefficient identity and $B_C(r,e_j)=0$ to obtain
$T(r,e_i,e_j)=\alpha_i b_{ij}$.
Extend $\alpha$ by zero on $K$ and put $t=\sum r_i\alpha_i$.
Since every radical vector vanishes on $K$, a second expansion gives
\begin{equation}\label{eq:tensor}
 T(r,e_i,e_j)=(t+r_i\alpha_i+r_j\alpha_j)b_{ij}.
\end{equation}

An active regular coordinate cannot have a zero $B_C$ row.
Otherwise its unit vector is radical. Invariance makes every other
$P_j$ independent of that coordinate, killing every cubic tensor
entry containing it. Its active identity then kills every remaining
$B_C$ edge, contradicting rank six.

For distinct $i,j$, write $S_{ij}=T(r,e_i,e_j)$. The preceding
contractions, including the exceptional rows, give
\[
 S_{ij}=r_i\alpha_i b_{ij}=r_j\alpha_j b_{ij}.
\]
For a fixed $i$, the comparison with \eqref{eq:tensor} is
\[
\begin{array}{c|c|c}
\text{state of }j&S_{ij}\text{ from the }j\text{-contraction}
 &S_{ij}\text{ from \eqref{eq:tensor}}\\\hline
 r_j=0&0&(t+r_i\alpha_i)b_{ij}\\
 r_j=1,\ \alpha_j=0&0&(t+r_i\alpha_i)b_{ij}\\
 r_j=\alpha_j=1&b_{ij}&(t+r_i\alpha_i+1)b_{ij}
\end{array}
\]
Choose active regular $c$ and $r$ with $r_c=1$, so
$r_c\alpha_c=1$. If $t=0$, each row of the table forces
$b_{cj}=0$. This would make the $c$ row zero. Hence $t=1$.
For any edge $b_{ij}=1$, the same comparisons now force
$r_i=r_j=\alpha_i=\alpha_j=1$. Indeed two zero $r$ values make
the zero contraction disagree with \eqref{eq:tensor}; one zero
and one nonzero make the two expressions respectively zero,
$\alpha_j$, and $1+\alpha_j$. Thus all nonzero rows are regular
and active. An exceptional coordinate would have a zero row,
which is incompatible with its coordinate functional belonging
to the row space. Hence $K$ is empty.

All derivatives are now rigid. Commutation as in
Lemma~\ref{lem:rigidintegrate} gives a complete active block $A$.
The chosen radical vector is one on $A$, so $|A|$ is odd; rank six
makes $|A|=7$. Zero character forces the common linear coefficient
of $C$ to be one. After an affine gauge,
\[
 C=\gamma+E_1(A)+E_2(A),\qquad
 D=\gamma E_1(A)+E_2(A)+E_3(A).
\]

For $c,d\in A$, put $U=A-c-d$,
$q=\gamma+E_1(U)+E_2(U)$ and $\kappa=1+E_1(U)$.
The triangle at $b=0$ gives $q(1+H_u(c,d))=0$.
The rank-four quadratic $1+q$ has nonzero intrinsic character
on its all-one radical direction. Thus $H_u=q$ or one.
The $b=1$ triangle excludes the latter: it would require
$(\gamma+1+E_2(U))(1+E_1(U))=0$, whose cubic part is the
nonzero $E_3(U)$. Hence every old Hessian equals $q$.

For active $c$ and outside $z$, set
$P=\gamma+E_1(A-c)+E_2(A-c)$ and $\kappa=1+E_1(A-c)$.
The two $b$-states give $PH_u(c,z)=(P+\kappa)H_u(c,z)=0$.
Lemma~\ref{lem:ann6} applied to $1+P$ gives
$H_u(c,z)=0$ or $1+P$. The latter requires
$\kappa(1+P)=0$, again with a nonzero cubic top part.
Thus all mixed Hessians vanish. Integration gives
$u_A=\gamma E_2(A)+E_3(A)+E_4(A)$ and isolates the stated
symmetric nine-component. Its cardinality formula lifts it.
If no regular derivative is active, the definition of $K$ gives
$D=D(K)$ directly.
\end{proof}

\section{Persistent original cores}\label{sec:cores}
There are two ways a finite fact enters the all-size proof. At rank six,
a classification has full activity and fixed-slice uniqueness. At rank
four, a connected original core persists and forbidden extensions prevent
every attachment. Both arguments retain actual original coordinates.

\subsection{An actual six-coordinate old core}
\begin{theorem}[Rank six, zero character]\label{thm:rank6zero}
If $\rank B_C=6$ and $\rho_C=0$, the twin component is isolated on
eight or nine coordinates. Up to relabelling and affine output terms,
it is one of the symmetric or four-pair forms in
Proposition~\ref{finite:c8} or the symmetric nine-form in
Lemma~\ref{lem:regular}. Every connected system in this class lifts.
\end{theorem}
\begin{proof}
The active-regular branch is already covered by
Lemma~\ref{lem:regular}. Otherwise $D=D(K)$ for the exceptional
original-coordinate set $K$, with $k=|K|\le6$. Put $X=W-K$.
Choose $c\in K$ with $P_c=\Delta_cD\ne0$.
Taking the coefficient of an outside monomial $zw$ in
$(1+C|_{c=0})P_c=0$ gives $b_{zw}P_c=0$ and hence $b_{zw}=0$.
In the original ordering $K,X$ the polar matrix is therefore
\[
 B_C=\begin{pmatrix}A&M\\M^{\mathsf t}&0\end{pmatrix}.
\]
By the definition of $K$, every radical vector has zero
$K$-coordinates. The radical is exactly $\{0\}\times\ker M$,
so rank-nullity gives
\begin{equation}\label{eq:rankidentity}
 6=k+\rank M.
\end{equation}

Choose a set $Z\subseteq X$ of ORIGINAL columns forming a column
basis of $M$. The principal matrix on $K\cup Z$ is nonsingular.
Indeed a kernel vector $(x,y)$ has $M_Z^{\mathsf t}x=0$ and hence
$M^{\mathsf t}x=0$. Its extension by zero to the other outside
coordinates is radical in the original matrix; therefore $x=0$,
and the independent columns of $M_Z$ then force $y=0$.
By \eqref{eq:rankidentity}, $|K\cup Z|=6$.

Set every other coordinate to zero. This actual eight-coordinate
restriction retains rank six and the same nonconstant $D$.
The finite classification in Proposition~\ref{finite:c8} says that $D$
uses every one of its six old coordinates. But $D$ ignores $Z$.
Thus $Z$ is empty, $k=6$ and $M=0$. Outside unit vectors are now
radical; zero intrinsic character removes their linear coefficients
in $C$. Both $C$ and $D$ depend only on $K$.

Fix ANY assignment of $X$ and restrict to $\{a,b\}\cup K$.
The pair $(C,D)$ is unchanged. After removing affine terms,
Proposition~\ref{finite:c8} gives a unique normalized $u$ for this pair.
Hence all old-old Hessians $H_u(c,e)$ are independent of $X$.
No $u$ monomial can contain two $K$ coordinates and an outside one.
It follows that $H_u(c,z)$, $c\in K,z\in X$, is independent of
all $K$ coordinates. The original triangle $(a,c,z)$ is
$(P_c,0,H_u(c,z))$. Every $P_c$ is nonzero by the same finite
list. An old assignment with $P_c=1$ forces $H_u(c,z)=0$
at every outside assignment.

All mixed Hessians vanish, giving an isolated eight-point component
from the nineteen labelled forms. Its symmetric members have direct
cardinality lifts; its four-pair members have
\eqref{eq:spikelift}, proved below. Together with the regular branch
this proves the statement. A connected $F$ has no remaining nonlinear
outside component.
\end{proof}

\begin{proposition}[The four-pair lift]\label{prop:spikelift}
The integer potential \eqref{eq:spikelift} is a full lift of
\eqref{eq:spike}.
\end{proposition}
\begin{proof}
For $m$ pairs put
$g(k,t)=t+\binom t2+\mathbf1_{\{k=m\}}$.
We use the calculation only at $m=4$. At a base $U$, $k,t$ are its
actual numbers of single and full pairs. An available direction has
type $E$ if its mate is absent from $U$, and type $S$ if its mate is
present. Full pairs supply no available direction. Direct differences
of $g$ give the four pair Hessians:
\[
\begin{array}{c|c}
\text{available pair type}&h_G(U;i,j)\\\hline
\text{same empty pair}&t+1-2\mathbf1_{\{k=m-1\}}\\
E,E\text{ in distinct pairs}&\mathbf1_{\{k=m-2\}}\\
E,S\text{ in distinct pairs}&-\mathbf1_{\{k=m-1\}}\\
S,S\text{ in distinct pairs}&1+\mathbf1_{\{k=m\}}
\end{array}
\]
For example, the first is $g(k,t+1)+g(k,t)-2g(k+1,t)$;
the second is $g(k+2,t)+g(k,t)-2g(k+1,t)$.
For the last two use respectively
\[
\begin{split}
&g(k,t+1)+g(k,t)-g(k+1,t)-g(k-1,t+1),\\
&g(k-2,t+2)+g(k,t)-2g(k-1,t+1).
\end{split}
\]
The occupancy bounds are $k+t\le m-1$ for a same-pair Hessian,
$k+t\le m-2$ for $E,E$, $1\le k$ and $k+t\le m-1$ for $E,S$,
and $2\le k$, $k+t\le m$ for $S,S$. They remove indicator terms
outside the displayed formulas.

If two directions share a pair and the third is $E$, the triangle is
$(p,q,q)$ with $p=t+1$, $q=\mathbf1_{\{k=m-2\}}$ and
$k+t\le m-2$. Thus $p\ge q$; if $q$ is odd, $t=0$ and $p=q=1$.
If the third is $S$, put $d=\mathbf1_{\{k=m-1\}}$.
The triangle is $(t+1-2d,-d,-d)$ with $1\le k$, $k+t\le m-1$.
The repeated value is a minimum since $t+1-d\ge0$; when it is odd,
$d=1,t=0$ and all three entries equal $-1$.

For directions in three distinct pairs, the remaining four cases,
up to order, are
\[
\begin{array}{c|c}
EEE&(0,0,0)\\
EES&(\mathbf1_{\{k=m-2\}},0,0)\\
ESS&(-d,-d,1),\quad d=\mathbf1_{\{k=m-1\}}\\
SSS&(q,q,q),\quad q=1+\mathbf1_{\{k=m\}}.
\end{array}
\]
Every minimum repeats. These six types exhaust all triangles, so
Proposition~\ref{prop:localfull} gives every full relation.
At four pairs, the parity of $t+\binom t2$ is the first two sums
of \eqref{eq:spike}, and $\mathbf1_{\{k=4\}}$ is the product of the
four Boolean pair sums. Hence $G\equiv F_\ast$.
The displayed cases also verify RES separately: an even repeated
value gives at most one odd entry; an odd repeated value in either
same-pair case has an odd third entry; $ESS$ has parity $001$ or $111$;
and the other distinct-pair cases give at most one odd entry or an
equal triple. No parity triangle has weight two. This conclusion is
not inferred from integer repeated minima alone.
\end{proof}

\subsection{A persistent rank-four block}
\begin{theorem}[Six- or seven-point ceiling]\label{thm:rank4}
Every connected degree-at-most-four RES with variable twins and
$\rank B_C=4$ has six or seven coordinates and has an integer full lift.
No intrinsic-character hypothesis is needed.
\end{theorem}
\begin{proof}
An alternating rank-four matrix has a nonsingular principal
four-by-four submatrix: pivot on a nonzero original two-by-two block;
the alternating Schur complement has rank two and a nonzero
original-index edge, giving the required four indices.
Let $T$ be these four old coordinates and $X=W-T$.
The quartics $abx_ix_j$ on its nonzero edges survive every outside
fixing, since degree is at most four. Thus $\{a,b\}\cup T$ is a
connected six-core under every fixing. Restricted rank is still
exactly four, between the rank of this principal block and the
original rank.

If $\Delta_i\Delta_jD\ne0$ for outside $i\ne j$, fix the other
outside coordinates at a witnessing assignment. The actual
eight-coordinate face on $\{a,b\}\cup T\cup\{i,j\}$ has a
nonzero restricted second derivative, so its $D$ contains a monomial
$ijM(T)$, where $M$ may be constant. The term $(a+b)D$ therefore
supplies a monomial $aijM(T)$ of $F$, joining both $i,j$ to the
six-core. Only the other outside coordinates were fixed; all of $T$
remains in this face.
No cancellation with $u$ or $abC$ is possible, since their twin
patterns differ. It contradicts Proposition~\ref{finite:e8}.
Consequently
\[
 D=H(T)+\sum_{z\in X}A_z(T)z.
\]
If two coefficients $A_i,A_j$ were nonzero, set the other outside
coordinates to zero. Both $i,j$ again connect to the persistent
core, contradicting the same eight-point exclusion. Their one-sets
in $T$ need not intersect. Hence $D$ uses $T$ and at most one
additional outside coordinate.

If $D$ uses only $T$, it remains nonconstant at every outside
assignment. Any coupling of the six-core to an outside $z$ has
a nonzero mixed Hessian. Fix other outside coordinates at a witness.
The resulting connected seven-coordinate face has rank four and
$D$ independent of $z$, contradicting Proposition~\ref{finite:u7}.
This removes couplings through $u$ as well as $C$.

Otherwise $D=H(T)+A_z(T)z$ with $A_z\ne0$.
The seven-core $\{a,b\}\cup T\cup\{z\}$ persists connectedly under
every other outside fixing. Any remaining attachment gives a
connected eight-face of rank four and nonconstant $D$, contradicting
Proposition~\ref{finite:e8}. All mixed terms therefore vanish.
The isolated component has exactly six or seven coordinates;
Proposition~\ref{prop:imports} lifts it. Connectedness removes the
outside remainder.
\end{proof}

\section{Affine twin Hessians and assembly}\label{sec:affine}
\begin{theorem}[Polar rank zero]\label{thm:rankzero}
Every connected degree-at-most-four RES with a variable twin pair
and $\rank B_C=0$ has an integer full lift.
If $C$ is nonconstant, its twin component is isolated and reduces
to a cubic core, a core on at most five coordinates, or an
AND expansion of a cubic RES.
\end{theorem}
The complete affine-layer and mixed-Hessian argument is in
Appendix~\ref{app:affine}. Its constant cases are worth separating:
$C=0$ forces every $\Delta_cD=0$ by \eqref{eq:annidentity}, contrary
to the hypothesis; $C=1$ invokes the uniformly odd-pair theorem
of Appendix~\ref{app:controls}. The latter uses a degree restriction
on an ordinary matroid nullity, not a bound on the degree of the
closure function, whose higher terms may cancel.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
An alternating matrix has even rank. Rank zero is
Theorem~\ref{thm:rankzero}, rank four is Theorem~\ref{thm:rank4},
and rank at least eight is Theorem~\ref{thm:high}.
At rank six the intrinsic radical character is either nonzero or
zero, covered respectively by Theorems~\ref{thm:rank6nonzero}
and \ref{thm:rank6zero}. These cases exhaust every rank other than two.
In the component-isolation cases connectedness removes an unknown
nonlinear outside part. Each supplied component potential is an
integer full lift, and the removed affine output function is restored
by any integer affine representative.
\end{proof}

\subsection{Why rank two is a different boundary}
Let $A=\{a,b\}\sqcup Z$, with $Z\ne\varnothing$, and introduce $x,y$.
The retained families
\begin{equation}\label{eq:ranktwofamilies}
 F_0=(1+xy)E_2(A),\qquad
 F_1=xyE_2(A)+E_3(A)
\end{equation}
are connected quartic RESs of unbounded size, with prescribed twins $a,b$.
Their coefficients are
\[
\begin{array}{c|cc}
&C&D\\ \hline
F_0&1+xy&(1+xy)E_1(Z)\\
F_1&xy+E_1(Z)&xyE_1(Z)+E_2(Z).
\end{array}
\]
Both polar ranks are two, while the intrinsic characters on the
radical coordinates $Z$ are respectively zero and $E_1(Z)$.

For completeness, start with cubic functions on $\{p\}\cup A$,
$H_0=(1+p)E_2(A)$ and $H_1=pE_2(A)+E_3(A)=E_3(A+p)$.
For $H_0$, a triangle inside $A$ has equal Hessians; a triangle
$(p,i,j)$ has vector $(t,t,1)$, where $t$ is the parity of the
remaining $A$-count. Both possibilities belong to $\PP$.
$H_1$ is symmetric, so is RES. Replacing $p$ by $xy$ preserves
RES directly: triangles without $x,y$ are old-face triangles;
one new direction with its mate absent has two zero incidences,
and with its mate present is an old triangle; a triangle $(x,y,i)$
has vector $(d,0,0)$. Cubic lifting and
Proposition~\ref{prop:and} give lifts of both families.
Their quartic terms $xyij$ connect every coordinate, and $D$
is nonconstant.

Thus there is no fixed coordinate ceiling for all connected
rank-two variable-twin systems in either character branch.
These are positive families, not obstructions or a classification.
They explain why the rank-four finite-ceiling argument cannot simply
be copied to the remaining rank.

\section{Scope, further extensions, and assurance}\label{sec:assurance}
\subsection{Scope and further directions}
The result concerns a prescribed variable transposition-twin pair
in the original coordinates and a connected interaction component.
Rank two and systems without such a reduction remain separate
questions. The four finite premises have exactly the domains in
Appendix~\ref{app:finite}. The nine-coordinate complete-quadratic
interface is sufficient here; no all-size classification of complete
quadratic graphs or nine-point existence-of-twins theorem is a
principal premise. The two earlier self-archived RES preprints retain
their distinct scopes~\cite{RES1,RES2}.

\subsection{Research standard, status and verification}
This preprint follows AIM-R v2.6 Accepted~\cite{AIMR}.
Its principal results retain candidate status. The analytic
restriction, integrability and isolation arguments are written here
and in the mathematical appendices. Four finite facts use retained
predicate-to-CNF examinations and complete contradiction-trace
records. The certificate-backed through-seven and analytic cubic
results imported from~\cite{RES1} are themselves candidate-status
results of a self-archived preprint. The former supplies the rank-four
ceiling's lift and the small affine-control cores; the latter supplies
the cubic and AND-collapsed affine-control cores, as detailed after
Proposition~\ref{prop:imports}.
These facts are distinct from an all-size proof audit.
There is no complete formalization or qualified-human examination
of the general argument. Existing internal component examinations,
actual finite execution and this edition's document checks are
described in the accompanying report. Adversarial AI reviews examined
the analytic argument and finite premises, including a reviewer-reported
independent re-encoding. The retained computational records and imported
results keep their documented verification scopes. The report gives exact review coverage and
affected-edition checks.

\subsection{AI assistance and actual human assessment}
GPT systems assisted with mathematical development, exposition and
internal examination. Claude (Anthropic) provided adversarial AI review;
the report records its scope.
Robert Barritz selected the target and retains responsibility for
release and corrections. No human mathematician has examined this work.

\subsection{Tools and computational resources}
The finite premises have computer-assisted verification records with
their exact checker trust bases. They were not rerun while preparing
this manuscript. LaTeX and PDF tools were used for document preparation.
No new solver search, census, construction or certificate replay was
performed in this stage.

\subsection{Reproducibility and supporting material}
The accompanying
\nolinkurl{RES_Structural_Sequel_v1_Support_2026-10-28.zip}
contains the article source, identical reading PDF,
\nolinkurl{VERIFICATION_REPORT.md}, exact claim/dependency map,
retained analytic sources, finite inputs and actual verification
records. Its manifest fixes their identities.
\nolinkurl{REBUILD.md} separates file/document checks from scientific
replay. The latter retains its earlier exact execution scope; no new
combined replay is claimed. The reading PDF and embedded PDF are
identical; the repository record supplies the public deposit identity.

\subsection{Reuse and corrections}
Original text and supporting mathematical material are offered under
CC0 1.0, subject to separately identified third-party rights.
The approved correction route is \url{https://tally.so/r/XxVr7O}.
Reports should identify the affected edition and claim. Material
corrections will be recorded in a versioned successor while preserving
the original evidence and review history.

\appendix
\section{Closure controls and auxiliary lifting}\label{app:controls}

This appendix supplies the analytic lifting tools used when the twin
Hessian is constant or affine. Boolean identities are over $\F$.
Nullities, binomial coefficients, heights and the Hessians denoted by
$h$ are ordinary integers. For a block $B$, write
$\operatorname{OR}_B(S)=[S\cap B\ne\varnothing]$ and
$\operatorname{AND}_B(S)=[B\subseteq S]$.

\subsection{Parity-preserving AND expansion}

\begin{proposition}\label{prop:and}
Suppose a Boolean function $A$ on $V$ has an integer full lift.
Replace one coordinate $x$ by two coordinates $p,q$, with $x=pq$.
The expanded Boolean function also has an integer full lift.
No RES assumption on either function is needed for this implication.
\end{proposition}

\begin{proof}
Let $H$ lift $A$. Add $2M\binom{|S|}{2}$, with the nonnegative integer
$M$ large enough to make every pair Hessian nonnegative. There are
only finitely many Hessians, each increases by $2M$, and every local
triangle receives the same increase. Thus the resulting $Q$ retains
parity and repeated minima. Next add an even modular term
$2L[x\in S]$, choosing $L$ so that
\[
 \delta_xK(T):=K(Tx)-K(T)\ge0
 \quad\text{for every }T\subseteq V-x.
\]
This is possible because the finitely many old marginals have a lower
bound. It changes no Hessian.

Let $\pi(S)$ retain $S\cap(V-\{x\})$ and include $x$ exactly when
both $p,q$ belong to $S$. Set $G=K\circ\pi$. At a base with neither
clone selected, the triangle $p,q,c$ has Hessians
$(\delta_xK,0,0)$; a triangle with one clone and two old directions
has two zero clone incidences and a nonnegative old Hessian.
Triangles with no clone are old triangles at $x=0$.
With exactly one clone in the base, the other acts exactly as $x$;
with both selected, only old triangles at $x=1$ remain.
These cases exhaust all bases and directions, so local minima repeat.
Proposition~\ref{prop:localfull} gives all full relations.
All added gauges were even, and hence $G$ has precisely the expanded
Boolean parity.
\end{proof}

\subsection{A uniformly odd pair integrates to a matroid}

\begin{proposition}\label{prop:closure-control}
Suppose $F$ is an RES on $W\sqcup\{a,b\}$ and
$H_F(U;a,b)=1$ for every $U\subseteq W$. After an affine output gauge,
there are an ordinary matroid $M$ on $W$, its integer nullity $N$,
and a Boolean function $q$ constant on closure classes, such that
\begin{equation}\label{eq:odd-closure-form}
 F(U,a,b)=\binom{N(U)+a+b}{2}+q(U)\pmod2.
\end{equation}
The set function $q$ is itself an RES. Moreover, if $c,e$ are
nonloops parallel in $M/U$ and $z$ is outside their parallel class,
then
\begin{equation}\label{eq:parallel-cross}
 H_q(U;c,z)=H_q(U;e,z)=0.
\end{equation}
An already dependent available element has zero incident $q$-Hessians.
\end{proposition}

\begin{proof}
Write the four fibers as $u,u+A,u+B,u+A+B+1$.
Triangles containing $a,b$ imply $\Delta_cA=\Delta_cB$ for every old
$c$. Point gauges therefore give
\[
 F=u+(a+b)d+ab,\qquad d(\varnothing)=0.
\]
For old $c,e$, put $p=\Delta_cd$, $r=\Delta_ed$,
$h=H_u(c,e)$ and $t=H_d(c,e)$ at a common base.
The triangles before and after adjoining $b$ give
$(p,r,h)$ and $(p,r,h+t)$. If $(p,r)\ne(0,0)$, membership in the
allowed Boolean triangles determines the third entry uniquely.
Consequently
\begin{equation}\label{eq:nullity-P}
 H_d(U;c,e)=1\ \Longrightarrow\
 \Delta_cd(U)=\Delta_ed(U)=0.
\end{equation}

Read each Boolean edge increment $\Delta_cd(U)$ as an integer in
$\{0,1\}$. Its change across an $e$-edge is zero when $t=0$.
When $t=1$, \eqref{eq:nullity-P} makes that change one.
Thus the two integer changes on every square agree. Adjacent
transpositions of an ordering of a set prove path independence,
so these increments integrate uniquely to an integer $N$ with
$N(\varnothing)=0$. Its increments are zero or one and its Hessians
are nonnegative. Therefore $r_M(U)=|U|-N(U)$ is normalized,
monotone, submodular, integer-valued and bounded by $|U|$; it is an
ordinary matroid rank function. Integration gives $d=N\bmod2$.

Put $v=u+\binom N2\bmod2$. If either lower nullity increment on an
old square equals one, its nullity Hessian is zero, and the binomial
Hessian is exactly the forced value of $H_u$. Hence $H_v(c,e)=0$
on such a square. For each noncoloop $c$, its dependent region is
nonempty and upward closed. Along any upward edge there, the
$c$-marginal of $v$ is unchanged. Subtract its constant value at
$W-c$ as a point gauge. For coloops use the zero gauge.
The resulting function has zero marginal whenever the adjoined
element is dependent. It is therefore constant under adjoining
closure elements, giving $q$ and \eqref{eq:odd-closure-form}.

Closure invariance gives zero incident Hessians for elements already
in $\operatorname{cl}_M(U)$. Among the remaining available elements,
nullity Hessian one is exactly the parallel-pair relation in $M/U$.
For parallel $c,e$ and an outside $z$, closure invariance makes the
two cross $q$-Hessians equal, say $k$. The old faces $u$ and $u+d$
have opposite $c,e$ entries but those same two cross entries.
If $k=1$, one face has exactly two ones, proving
\eqref{eq:parallel-cross}. A triangle of available nonloops either
lies in one parallel class, with three equal $q$-Hessians; has
exactly one parallel pair, with two zero cross entries; or has no
parallel pair, when the binomial correction has zero Hessians and
the $q$-triangle is an old $u$-triangle. Thus $q$ is RES.
Finally
$\binom{N+a+b}{2}=\binom N2+(a+b)N+ab$
proves the displayed normal form.
\end{proof}

\subsection{The degree bound on ordinary controls}

\begin{lemma}\label{lem:nullity-controls}
The parity of an ordinary matroid nullity has Boolean degree at most
three exactly when the matroid is a direct sum of loops, coloops,
parallel blocks of sizes two or three, and $U_{2,3}$ or $U_{2,4}$.
\end{lemma}

\begin{proof}
Nullity parity satisfies \eqref{eq:nullity-P}; its Hessian ones form
parallel classes in contractions, so it is RES. A circuit $C$ has
nullity zero on proper subsets and one on $C$, giving ANF coefficient
one at $C$. Thus every circuit has size at most three.

A nontrivial parallel class must be a whole component. Otherwise a
circuit $cxy$ joins one class element $c$ to two outside elements,
and replacing $c$ by a parallel mate $e$ gives another circuit.
On $\{c,e,x,y\}$ there is exactly one parallel pair, all four triples
have nullity one, and the full set has nullity two. Its quartic
nullity-parity coefficient is $1+4+(2\bmod2)=1$, a contradiction.
A parallel block $B$ has nullity parity $E_1(B)+\operatorname{OR}_B$,
whose ANF consists of all monomials of degree at least two in $B$.
It therefore has size two or three.

Remove loops and parallel components. The remaining simple part has
homogeneous cubic nullity parity. On four labels its cubic support
has zero, one or four triples: two or three triples give some
singleton-context triangle exactly two ones. Two triples sharing a
pair consequently fill their four-set. Repeated pair completion
gives maximal complete cubic blocks, each of size at least three,
intersecting in at most one point.
Two blocks cannot meet at one point $c$: choose $x,y$ in one and
$z,w$ in the other; at base $\{y,w\}$ the triangle $(c,x,z)$ has
entries $(1,1,0)$. The cross triples are absent because they would
share a supported pair with one block. Thus the blocks are disjoint.

On a block $B$ the parity is $E_3(B)$. If $|B|\ge5$, use a
three-element base and two further directions. Their Hessian and
both lower increments are one, contradicting \eqref{eq:nullity-P}.
So $|B|=3$ or $4$. Its uniquely integrated nullity is
$\max(|S\cap B|-2,0)$, that of $U_{2,3}$ or $U_{2,4}$.
Unused simple coordinates are coloops.

Conversely the listed components have parity respectively linear,
zero, $E_2(B)+E_3(B)$, or $E_3(B)$, of degree at most three.
Nullity adds across ordinary matroid components, proving sufficiency.
\end{proof}

In a quartic odd-pair form, the coefficient of $a$ but not $b$ is
$d=N\bmod2$, so $\deg d\le3$. No bound on $\deg q$ follows: terms of
$q$ can cancel high-degree terms of $\binom N2$.

\subsection{Parallel controls split}

Each rank-one parallel component $B$ of $M$ contributes a separate
summand $\lambda_B\operatorname{OR}_B$ to $q$, even if the other
components have higher rank. Indeed, closure invariance makes the
$B$-dependence a function of its occupancy. At a base with $B$ empty,
choose distinct $c,e\in B$ and any available outside $z$.
Equation~\eqref{eq:parallel-cross} makes the mixed derivative of that
occupancy and $z$ zero. The occupancy marginal is consequently a
constant $\lambda_B$ at every outside state.

If all nonloop, noncoloop components are such blocks $B_i$, let $L$
be the loop set and $Z$ the coloop set. Then
\[
 q(S)=\sum_i\lambda_i\operatorname{OR}_{B_i}(S)+r(S\cap Z),\qquad
 N(S)=|S\cap L|+\sum_i\max(|S\cap B_i|-1,0).
\]
Here $r$ is an RES, obtained by restriction. An explicit integer
height of the controlled part is
\begin{equation}\label{eq:parallel-height}
 G_0=\binom{N+a+b}{2}
       -\sum_i\lambda_i\operatorname{OR}_{B_i}.
\end{equation}
At a base, put $k=N+a+b$. Available directions fall into the
dependent class (loops, available $a,b$, and remaining elements of
occupied blocks), the separate unoccupied blocks, and coloops.
The Hessians of \eqref{eq:parallel-height} are
\[
 1\ \text{within the dependent class},\qquad
 k+\lambda_i\ \text{within an unoccupied }B_i,\qquad
 0\ \text{between classes}.
\]
For the second formula a pair from an empty block increases nullity
by one, while neither single element does; the negative OR contributes
$\lambda_i$. All values are nonnegative. Every triangle has three
equal entries or two zero cross entries. This proves the controlled
lift by Proposition~\ref{prop:localfull}. If $r$ has a lift, add enough
even cardinality curvature to that separate lift to make its Hessians
nonnegative and sum the two potentials. Conversely a full lift
restricts to a lift of $r$. Thus this part leaves precisely a
disjoint coloop-only problem, not an arbitrary unresolved extension.

\subsection{The only remaining control interaction}

Suppose the ordinary matroid has a component $B=U_{2,m}$, $m=3$ or
$4$, and write the other coordinates as $V$. This rank two is an
ordinary \emph{matroid control rank}, not the polar twin rank left
open by the main theorem.

For a fixed outside state $T$, closure invariance gives values $r(T)$
at the empty $B$ state, $q_i(T)$ at singleton $i$, and $t(T)$ at
every state of size at least two. After contracting $i$, the other
$B$ elements are parallel. Equation~\eqref{eq:parallel-cross} makes
$q_i+t$ constant in $T$, say $\alpha_i$. With $w=r+t$,
\begin{equation}\label{eq:uniform-q}
 q(S,T)=r(T)+w(T)\operatorname{OR}_B(S)
                +\sum_{i\in B}\alpha_i[S=\{i\}].
\end{equation}
Both $r,w$ are closure-invariant on $V$.

For $m=4$, the nullity parity $d_B=E_3(B)$ has zero coefficient on
the full four-set. In
$\binom{N_B+N_V}{2}=\binom{N_B}{2}+\binom{N_V}{2}+N_BN_V$,
the coefficient on $B$ together with any nonempty outside monomial
is therefore precisely its coefficient in $w$. Degree at most four
forces $w$ constant. If $d_V$ had a nonlinear monomial, its product
with any triple of $B$ would now be an uncancelled term of degree at
least five. Thus $d_V$ is affine, and $V$ contains only loops and
coloops.

For $m=3$, the same coefficient argument on $B$ together with an
outside monomial of degree at least two yields
\begin{equation}\label{eq:uniform-cancellation}
 w+d_V=c+\sum_{z\in V}\ell_z z .
\end{equation}
This explicitly permits the high-degree cancellation; it does not
assume $\deg q\le4$. If $w$ is constant, $d_V$ is affine and again
only loops and coloops remain. Otherwise, on any changing outside
edge $z$ at state $T$, the $q$-triangle $(i,j,z)$ at empty $B$ has
entries
\[
 (w(T)+\alpha_i+\alpha_j,\ 1,\ 1).
\]
RES forces $\alpha_i+\alpha_j=1+w(T)$ for all three pairs. Summing
the three equations gives $w(T)=1$, and all $\alpha_i$ are equal.
Every changing edge of $w$ goes from one to zero: $w$ is antitone
as an ordinary zero-one function.

For each noncoloop $z$, choose a base where it is dependent.
Closure invariance gives $\Delta_zw=0$ there, while $\Delta_zd_V=1$,
so \eqref{eq:uniform-cancellation} gives $\ell_z=1$. Let $M_0$ be
the restriction to the noncoloops of $M|V$. Hence
\[
 w(T)=c+(r_{M_0}(T\cap E(M_0))\bmod2)
                  +\sum_{\text{selected coloops }z}z .
\]
Rank at least two in that restriction gives an independent chain
with values $c,c+1,c$, contradicting antitonicity. A remaining
nontrivial rank-one component is also impossible: its occupancy
splits from $q$ by the preceding subsection, whereas this formula
would make $w$ depend on that occupancy in \eqref{eq:uniform-q}.
Thus only loops and coloops remain. An antitone nonconstant affine
Boolean function on coloops is $w=1+x$ for exactly one coloop $x$.
For every other outside $z$, the triangle $(i,x,z)$ at empty $B$
has entries $(1,0,H_r(x,z))$, so $H_r(x,z)=0$.
Consequently $r$ splits off a modular $x$ term and a function of
the remaining coloops.

We have proved that $B$ is the only nontrivial control component.
Either it is uncoupled from the coloops, or it is $U_{2,3}$ with
exactly the displayed one-coloop coupling. Arbitrarily many loops
are still allowed.

\subsection{Integer heights of the reduced cores}

First consider an uncoupled $B=U_{2,m}$, $m=3,4$. Let $K$ be the
loop coordinates, including $a,b$, and put $k=|S\cap K|$ and
$N_B(S)=\max(|S\cap B|-2,0)$. The controlled Boolean part is
\[
 u_B(S\cap B)+kN_B(S)+\binom k2\pmod2,\qquad
 u_B=\binom{N_B}{2}+q_B.
\]
The closure function $q_B$ has one value at empty, values $v_i$ at
singletons, and one value on all sets of size at least two.
Partition $B$ according to $v_i=0$ or $1$. Then $u_B$ depends only
on the two class counts, so Proposition~\ref{prop:twocount} supplies
an integer lift $H_B$. This is the two-count argument, with no
finite classification or cubic-removal premise. Add enough even
$\binom{|S\cap B|}{2}$ curvature that every pair Hessian of $H_B$
is at least one. Set
\begin{equation}\label{eq:uncoupled-height}
 G=H_B(S\cap B)+kN_B(S)+\binom k2.
\end{equation}
At an old base the available nullity increments have a common value
$g$: zero when its $B$-size is at most one, and one otherwise.
The old pair nullity Hessian $h_N$ is one exactly at $B$-size one.
Thus the Hessians of \eqref{eq:uncoupled-height} are
\[
 h_H+kh_N\quad\text{(old--old)},\qquad
 g\quad\text{(old--loop)},\qquad
 1\quad\text{(loop--loop)}.
\]
An all-old triangle has equal $h_N$ entries, so its minimum still
repeats. For two old directions and one loop, the two cross entries
are $g$; the old entry is nonnegative if $g=0$ and at least one if
$g=1$, since then $h_N=0$. One old and two loops give $(g,g,1)$,
and three loops give $(1,1,1)$. These are all triangle types.

In the coupled case $|B|=3$ and $w=1+x$, the common singleton
offset is a bit $\alpha$. Since
$\sum_i[S=\{i\}]=E_1(B)+\operatorname{AND}_B(S)$ over $\F$,
an affine output gauge gives
\[
 F=\binom k2+(k+\alpha)\operatorname{AND}_B
                     +(1+x)\operatorname{OR}_B\pmod2 .
\]
Use the ordinary integer height
\begin{equation}\label{eq:coupled-height}
 G=\binom k2+(k+\alpha)\operatorname{AND}_B
                     -(1-x)\operatorname{OR}_B .
\end{equation}
Its pair Hessians are exactly
\[
\begin{array}{c|c}
\text{pair type}&\text{Hessian}\\ \hline
\text{loop--loop}&1\\
x\text{--loop}&0\\
\text{old--loop}&[|S\cap B|=2]\\
\text{old--}x&[S\cap B=\varnothing]\\
\text{old--old}&
 \begin{cases}1-x,&|S\cap B|=0,\\ k+\alpha,&|S\cap B|=1.\end{cases}
\end{array}
\]
The old--old line exhausts bases admitting two old directions.
Three old directions have equal entries $1-x$.
Two old and $x$ give $(1,1,1)$ or $(k+\alpha,0,0)$;
two old and a loop have two zero cross entries and a nonnegative
old entry. One old with $x$ and a loop gives, up to order,
$(1,0,0)$, $(0,0,0)$ or $(0,1,0)$.
One old and two loops give $(0,0,1)$ or $(1,1,1)$.
The remaining types $x$ with two loops and three loops give
$(0,0,1)$ and $(1,1,1)$, respectively.
Thus every minimum repeats. Both heights have the required parity,
and Proposition~\ref{prop:localfull} gives all full relations.

\begin{theorem}\label{thm:oddpair}
Every connected degree-at-most-four RES with a uniformly odd
pair Hessian has an integer full lift.
\end{theorem}

\begin{proof}
Proposition~\ref{prop:closure-control} and the degree bound give
Lemma~\ref{lem:nullity-controls}. If the control has only parallel
nontrivial components, \eqref{eq:parallel-height} lifts its controlled
part. Otherwise the preceding reduction leaves one $U_{2,3}$ or
$U_{2,4}$ component, with heights
\eqref{eq:uncoupled-height} or \eqref{eq:coupled-height}.
The only unaccounted function is an RES on entirely separate
coloops. All its mixed Hessians with the controlled part vanish.
Connectedness excludes a separate nonlinear component; any affine
part is restored by an integer affine potential. This proves the
connected assertion without assuming that an arbitrary coloop-only
RES lifts.
\end{proof}

\section{Exact finite premises}\label{app:finite}

The all-size arguments use four finite statements.  This appendix specifies
their domains, the coefficient families that occur, and how the finite
certificates imply the statements.  The restriction and isolation arguments
in the main text are separate mathematical steps: neither a positive list
of examples nor a negative answer from a search is a substitute for them.
All affine coefficients are normalized to zero in the finite encodings.
An affine output term is restored by an integer affine potential.

\subsection{Complete quadratic graphs on nine coordinates}

For a finite set $A$, let $E_j(A)$ denote the elementary symmetric Boolean
polynomial of degree $j$.  A superscript $+$ on a supported polynomial
means that its monomials are interpreted as ordinary zero--one functions
and added over the integers.

\begin{proposition}[The finite complete-nine classification]\label{finite:c9}
Let $|E|=9$.  Every degree-at-most-four RES whose quadratic ANF
coefficients are all one has, after removal of its affine part, one of
the following $31$ labelled forms:
\begin{align}
 E_2(E)+\alpha E_3(E)+\beta E_4(E),
 &\qquad \alpha,\beta\in\F, \label{eq:c9-symmetric}\\
 E_2(E)+x\{\alpha E_2(B)+\beta E_3(B)\},
 &\qquad B=E\setminus\{x\},\quad
 (\alpha,\beta)\in\{(1,0),(0,1),(1,1)\}. \label{eq:c9-star}
\end{align}
There is no hypothesis of connectedness or of a prescribed twin pair.
\end{proposition}

The four symmetric forms and three choices at each of the nine possible
centres are distinct.  The finite encoding has one coefficient variable
for each triple or four-set, hence $210$ primary variables; the quadratic
coefficients are fixed to one.  Each pair Hessian is therefore one plus
the XOR of its contributing higher coefficients.  Its three higher
parities must avoid weight one, equivalently the actual Hessian triangle
must avoid weight two.  The encoding includes every context and every
available triangle.  Finally it excludes exactly the $31$ complete
coefficient assignments in \eqref{eq:c9-symmetric}--\eqref{eq:c9-star}.
The contradiction certificate, together with the literal semantic
alignment described below, proves that no further assignment is possible.
The following proposition supplies a direct lifting verification for
every displayed family.

\begin{proposition}[The complete-nine lifting interface]\label{prop:complete-nine}
Every degree-at-most-four RES on nine coordinates with complete
quadratic ANF graph has an integer full lift.  More precisely, write
\[
 F=L+E_2(E)+C_3+D_4
\]
with $C_3,D_4$ its supported cubic and quartic polynomials.  For any
integer affine $\ell$ with parity $L$,
\[
 G=\ell+E_2(E)-C_3^+-D_4^+
\]
is such a lift.
\end{proposition}

\begin{proof}
Use Proposition~\ref{finite:c9}.  At a context $U$ and an available pair
$i,j$, let $N_U(i,j)$ be the ordinary number of supported higher
monomials containing $i,j$ whose other coordinates lie in $U$.  The
integer Hessian is
\[
 h_G(U;i,j)=1-N_U(i,j).
\]
Thus it suffices that the three $N$-counts on an available triangle have
a repeated maximum.

For \eqref{eq:c9-symmetric}, the three counts all equal
$\alpha |U|+\beta\binom{|U|}{2}$, with $\alpha,\beta$ represented by
zeroes and ones.  For \eqref{eq:c9-star}, first suppose that all three
available directions lie in $B$.  Put $k=|U\cap B|$ and
$t=\mathbf1_{\{x\in U\}}$.  Each higher count is
$t(\alpha+\beta k)$.  If instead $x$ is one of the available
directions and $i,j\in B$ are the other two, the three counts are,
up to order,
\[
 \left(0,\ \alpha k+\beta\binom{k}{2},\
             \alpha k+\beta\binom{k}{2}\right),
 \qquad k=|U\cap B|.
\]
The repeated entry is nonnegative and is a maximum.  These exhaust the
triangles.  Consequently the integer Hessian minimum repeats everywhere,
and Proposition~\ref{prop:localfull} gives every full flag relation.
The signs of the higher coefficients do not change their parity, so
$G\equiv F\pmod2$.  Affine additions change no pair Hessian.
\end{proof}

Only the nine-coordinate classification and these explicit count
identities are used here.  No classification on larger ground sets,
no propagation from nine-subsets, and no small-context unique-maximum
exclusion is a premise of this interface.

\subsection{The nineteen eight-coordinate rank-six cores}

\begin{proposition}[The finite rank-six core classification]\label{finite:c8}
Let $E=W\sqcup\{a,b\}$ with $|W|=6$.  Suppose an affine-normalized
degree-at-most-four RES has the prescribed variable twins
\[
 F=u(W)+(a+b)D(W)+abC(W),\qquad D\text{ nonconstant},
\]
and $\operatorname{rank}B_C=6$.  Then $F$ is one of the following
nineteen labelled functions:
\begin{enumerate}
\item the four symmetric functions
\[
 F=\gamma E_2(E)+\lambda E_3(E)+E_4(E),
 \qquad \gamma,\lambda\in\F;
\]
\item the fifteen functions obtained by matching the six coordinates of
$W$ into three pairs $P_1,P_2,P_3$, with $P_0=\{a,b\}$, and putting
\[
 F=\sum_{i=0}^3Y_i+\sum_{0\le i<j\le3}Y_iY_j+
       \prod_{i=0}^3L_i,\qquad
 Y_i=\prod_{x\in P_i}x,\quad L_i=\sum_{x\in P_i}x.
\]
\end{enumerate}
There is no connectedness filter, no restriction on the quadratic
part of $F$, and no height or collapse ansatz in this finite domain.
\end{proposition}

Two consequences of the displayed formulas are especially important.
Every old coordinate occurs nontrivially in $D$, and $(C,D)$ determines
the normalized $u$ uniquely.  Indeed, in the symmetric case,
\[
 C=\gamma+\lambda E_1(W)+E_2(W),\qquad
 D=\gamma E_1(W)+\lambda E_2(W)+E_3(W).
\]
The constant and linear coefficients of $C$ determine $\gamma,\lambda$;
each derivative of $D$ has a nonzero quadratic part.  In the paired
case,
\[
 C=1+Y_1+Y_2+Y_3,\qquad D=L_1L_2L_3,
\]
so the three quadratic edges of $C$ determine the matching, and each
derivative of $D$ is the nonzero product of the other two pair sums.
The complete quadratic graph and a three-edge matching cannot be
confused.  These observations prove full activity and uniqueness
directly from the list; they are not assumptions that a small
configuration extends to a larger one.

For this classification the primary variables are all degree-two,
degree-three and degree-four coefficients on eight labels:
$28+56+70=154$ variables.  Twin symmetry is imposed by equality of
the coefficients obtained by exchanging $a,b$.  The nonconstant-$D$
condition is the disjunction of its nonconstant coefficients.
Rank six is imposed by the nonzero six-by-six Pfaffian of $B_C$.
The final nineteen clauses exclude the nineteen full normalized
vectors above.  The resulting contradiction proves exhaustiveness
after the predicate-to-clause correspondence is checked.  The
symmetric forms are RES by equal Hessians; the paired form has the
separate parity-triangle verification accompanying its occupancy lift.
The retained literal positive checks are additional evidence, distinct
from the exhaustion certificate.

\subsection{The two rank-four exclusions}

\begin{proposition}[The connected eight-coordinate exclusion]\label{finite:e8}
There is no affine-normalized degree-at-most-four RES on eight
original coordinates with prescribed twins $a,b$, nonconstant $D$,
$\operatorname{rank}B_C=4$, and connected interaction graph.
No intrinsic radical-character condition is imposed.
\end{proposition}

\begin{proposition}[The unused-coordinate seven-point exclusion]\label{finite:u7}
There is no affine-normalized degree-at-most-four RES on seven
original coordinates with prescribed twins $a,b$, nonconstant $D$,
$\operatorname{rank}B_C=4$, connected interaction graph, and $D$
independent of a specified old coordinate $z$.
No intrinsic radical-character condition is imposed.
\end{proposition}

The specified coordinate in Proposition~\ref{finite:u7} may be relabelled;
the statement does not assume that every restriction of a connected
function stays connected.  The main proof constructs a connected
restriction before invoking either exclusion.  Likewise, the
eight-coordinate exclusion is not a bound on the support of every
rank-four quadratic function.  Its use depends on a persistent
connected core in the original coordinates.

These encodings use the full affine-normalized coefficient universe,
with $154$ primary variables on eight labels and $91$ on seven.
Twins and nonconstant $D$ have the same literal meaning as above.
On the six old coordinates of the eight-point problem, rank four
means that at least one order-four principal Pfaffian is nonzero
and the order-six Pfaffian is zero.  On the five old coordinates
of the seven-point problem, a nonzero order-four principal
Pfaffian already gives rank four.  For distinct $i,j,k,l$ the
order-four polynomial is
\[
 b_{ij}b_{kl}+b_{ik}b_{jl}+b_{il}b_{jk}.
\]
All arithmetic in these rank predicates is over $\F$.

Connectedness is encoded by requiring a supported nonlinear monomial
to cross every proper bipartition of the ground set.  Fixing one side
to contain a distinguished coordinate removes complementary
duplicates, leaving $127$ cuts on eight labels and $63$ on seven.
This is precisely connectedness of the ANF interaction graph.
For the seven-point exclusion, every coefficient of $D$ containing
the specified old coordinate is set to zero.  These are eleven
coefficient conditions: one linear, four quadratic and six cubic.
The encodings add no zero-character, polynomial-height, or
symmetry condition beyond the prescribed twin pair.  An explicit
nonzero-quartic clause is redundant because the stipulated nonzero
quadratic rank of $C$ already supplies a quartic term of $F$.

\subsection{Certificate semantics and proof validity}

For clarity, the finite logical architecture is the same in all four
cases.  Every literal Hessian is the XOR of exactly its contributing
ANF coefficients.  Each XOR or auxiliary product gate has a complete
truth-table encoding and therefore a total unique extension from
its inputs.  At each context, three clauses forbid exactly the
three weight-two assignments of the actual Hessian triangle.
The complete-quadratic encoding uses the equivalent complemented
higher-parity form described above.  All
$\binom n3 2^{n-3}$ triangles occur.  The remaining clauses are exactly
the stated rank, symmetry, connectivity, activity, unused-coordinate,
or excluded-vector predicates.

\begin{center}
\begin{tabular}{lrrrr}
\toprule
Finite fact & Excluded & Variables & Clauses & RUP additions\\
\midrule
Complete nine, Proposition~\ref{finite:c9} & $31$ & $35\,959$ & $159\,152$ & $12\,991$\\
Rank-six eight, Proposition~\ref{finite:c8} & $19$ & $12\,279$ & $53\,980$ & $37\,410$\\
Connected eight, Proposition~\ref{finite:e8} & $0$ & $12\,354$ & $54\,344$ & $91\,029$\\
Unused seven, Proposition~\ref{finite:u7} & $0$ & $3\,476$ & $15\,332$ & $5\,663$\\
\bottomrule
\end{tabular}
\end{center}

The excluded column counts full normalized vectors explicitly blocked
after their positive classification: $31$ for complete nine and $19$
for rank-six eight. The two direct exclusions block no listed vector.

For each exact formula, the support supplies both an examination
accounting for its actual clauses and a retained contradiction trace.
These establish different implications.  Semantic alignment identifies
the mathematical models with the projected satisfying assignments;
proof replay establishes that no such assignment exists.  Neither
alone suffices.  Adding a clause by reverse unit propagation is sound:
the negation of the proposed clause yields a unit-propagation
contradiction in the current clauses.  Induction over the accepted
additions preserves consequence of the original formula.  Accepting
the empty clause therefore proves unsatisfiability.  Ignoring
deletions is sound because every retained clause was already a
consequence.

The connected-eight trace is covered by three contiguous
prefix-conditional segments, with addition ranges
\[
[0,30343),\qquad[30343,60686),\qquad[60686,91029).
\]
Each segment uses the original clauses and the exact preceding
additions.  Induction makes those preceding additions legitimate
premises.  Exact ordered coverage and acceptance of the original
terminal empty clause give the complete contradiction.  The support
binds the exact segment boundaries, preceding prefixes and terminal
empty clause to the retained complete composition.

The support records exact input and checker identities, semantic
examinations, replay receipts and rejection controls.  Three of
the finite facts reuse one RUP implementation; the complete-nine
receipt uses its separately identified implementation.  Reuse or
segmentation does not create a second independent checker.  These
are finite computer-assisted premises with the stated software
trust base, not formal-assistant proofs or qualified-human
examination of the general argument.

\section{The affine twin-Hessian reduction}\label{app:affine}
We prove Theorem~\ref{thm:rankzero}, keeping the original coordinates
throughout. Rank zero makes $C=\gamma+E_1(A)$ for its original
linear support $A\subseteq W$; put $X=W-A$.
The constant cases were separated in Section~\ref{sec:affine}.
Hence assume $A\ne\varnothing$.

\subsection{Layer constraints}
For $c\in A$, equation~\eqref{eq:annidentity} makes $D$ equal on
the endpoints of a $c$-edge whose lower $A$-weight $k$ satisfies
$k=\gamma$ modulo two. The graph between adjacent layers $k,k+1$
is connected: two $k$-subsets differing by one exchange connect
through their union, and every $(k+1)$-subset meets a $k$-subset.
For each fixed $X$ assignment, $D$ is constant on each paired pair
of layers. For $z\in X$, the same identity makes $D$ independent
of $z$ on every $A$-assignment with $C=0$.

If $\gamma=0$, every layer is paired to a $C=0$ layer, except
possibly the top even singleton layer, which itself has $C=0$.
Thus $D$ is independent of $X$ and symmetric on $A$.
If $\gamma=1$, every nonempty layer is similarly fixed independently
of $X$; only the empty $A$ state may vary. Therefore
\[
 D=d(|S\cap A|)+\prod_{c\in A}(1+c)H(X),
\]
where $H$ has zero constant. For $|A|\ge3$, $\deg D\le3$ forces
$H=0$: a nonconstant $H$ monomial multiplied by the full $A$
monomial has degree at least four and cannot cancel with $d$.

A symmetric cubic has the form
$\kappa+lE_1+mE_2+nE_3$; its derivative is
$l+mE_1+nE_2$ on the remaining variables.
For $\gamma=0$, vanishing at weights zero and two gives $l=n=0$
when $|A|\ge3$, with the same existing coefficient conclusion at
smaller supports. For $\gamma=1$, weights one and three give
$l=m,n=0$ when $|A|\ge4$; at $|A|=3$ only $l=m$ is imposed.
The nonconstant possibilities, apart from the removable constant
$\kappa$ in $D$, are
\begin{align}
 &\gamma=0,\ |A|\ge2:\quad D=E_2(A),\label{eq:aff0}\\
 &\gamma=1,\ |A|\ge4:\quad D=E_1(A)+E_2(A),\label{eq:aff1}\\
 &\gamma=1,\ |A|=3:\quad
 D=\lambda(E_1+E_2)+\nu E_3,\quad(\lambda,\nu)\ne(0,0),\label{eq:aff3}\\
 &\gamma=1,\ A=\{c,d\}:\quad
 D=(1+c)(1+d)H(X),\quad\deg H\le1,\label{eq:aff2}\\
 &\gamma=1,\ A=\{c\}:\quad D=(1+c)H(X),\quad\deg H\le2.\label{eq:affone}
\end{align}
In \eqref{eq:aff2} and \eqref{eq:affone}, the symmetric part has been
absorbed into the factor $H$, after removing a constant from $D$ by an
affine output gauge. This renamed $H$ may have a nonzero constant term;
the earlier convention $H(0)=0$ applies only to the preceding layer
decomposition.
For $\gamma=0,|A|=1$, the derivative constraints make $D$ constant,
which is excluded.

\subsection{Cubic and five-point components}
For distinct $c,d\in A$, in the first three cases let
$p=\Delta_cD|_{d=0}=\Delta_dD|_{c=0}$,
$R_0=\Delta_c\Delta_dD$ and $V=\Delta_c\Delta_du$.
The triangles $(a,c,d)$ before and after adjoining $b$ are
\[
 (p,p,V),\qquad(p+1,p+1,V+R_0).
\]
Membership in $\PP$ forces
\begin{equation}\label{eq:affV}
 V=1+R_0(1+p).
\end{equation}
In \eqref{eq:aff0}, $p=E_1(A-c-d),R_0=1$, so
$u_A=E_3(A)$ up to affine terms. The component is $E_3(A+a+b)$.
In \eqref{eq:aff1}, $p=1+E_1(A-c-d),R_0=1$, giving
$u_A=E_2(A)+E_3(A)$ and the cubic component
$E_2(A+a+b)+E_3(A+a+b)$.
In \eqref{eq:aff3}, if $e$ is the remaining coordinate,
$p=\lambda(1+e)$ and $R_0=\lambda+\nu e$; hence
$V=1+(\lambda+\nu)e$ and
$u_A=E_2(A)+(\lambda+\nu)E_3(A)$.
That core has five coordinates.

These are isolated components. For $z\notin A$, both $C,D$ are
independent of $z$, and the triangle $(a,c,z)$ is
$(\Delta_cD+b,0,\Delta_c\Delta_zu)$.
Varying $b$ forces the last entry to vanish. Thus there are no
mixed $u$ monomials either. Cubic or through-seven lifting applies.

\subsection{Two old support coordinates}
In \eqref{eq:aff2}, equation~\eqref{eq:affV} gives
$\Delta_c\Delta_du=1$. If $z$ has coefficient one in the affine
$H$, write $H_0=H|_{z=0}$. Triangles $(a,c,z)$ and $(a,d,z)$,
in the two $b$-states, give
\[
 \Delta_c\Delta_zu=(1+d)H_0,\qquad
 \Delta_d\Delta_zu=(1+c)H_0.
\]
For example, at $d=1$ the first coordinate toggles alone and
forces $\Delta_c\Delta_zu=0$; at $d=0$ the vectors are
$(H_0,1,U)$ and $(H_0+1,1,U+1)$, forcing $U=H_0$.
Derivative commutation now yields
$0=\Delta_z\Delta_c\Delta_du=\Delta_d\Delta_c\Delta_zu=H_0$.
Thus a nonconstant $H$ is exactly one coordinate $z$, with zero
constant. The core is
\[
 cd+(a+b)(1+c)(1+d)z+ab(1+c+d).
\]
If $H$ is a nonzero constant the core has four coordinates;
if $H=0$, $D$ is constant and excluded.

For an unused $w$, the same triangles varying $b$ kill
$\Delta_c\Delta_wu,\Delta_d\Delta_wu$. In the nonconstant case,
$\Delta_z\Delta_wu$ is then independent of $c,d$; the triangle
$(a,z,w)$ at $c=d=0$ kills it. Hence the at-most-five-point core
is isolated and has a lift by Proposition~\ref{prop:imports}.

\subsection{One old support coordinate}
In \eqref{eq:affone}, write
$p_i=\Delta_iH|_{j=0}$ and $r_{ij}=\Delta_i\Delta_jH$.
At $c=0$, triangles $(a,i,j)$ in the two $b$-states have the
same cross entries and third entries differing by $r_{ij}$.
If $r_{ij}=1$, membership of both vectors in $\PP$ forces
$p_i=p_j=0$ as identities. Thus the quadratic edges of $H$ form
a matching and their endpoint linear terms vanish:
\[
 H=\eta+\sum_{\text{disjoint pairs }P}\prod_{x\in P}x+E_1(Z).
\]
The triangle $(a,c,i)$ in the two $b$-states also gives
\begin{equation}\label{eq:affoneintegrate}
 \Delta_c\Delta_iu=H|_{i=0}\,\Delta_iH.
\end{equation}
If there were two matching edges $xy,vw$, its right side for $i=x$
would contain the cubic monomial $yvw$, whereas the left side has
degree at most two. At most one edge remains.

With no edge, $H=\eta+E_1(Z)$, and
\eqref{eq:affoneintegrate} together with $(a,i,j)$ at $c=0$
integrates, up to affine terms, to
\[
 u=(1+c)E_2(Z)+\eta cE_1(Z).
\]
The component is cubic. An unused $w$ has
$\Delta_c\Delta_wu=0$ by $(a,c,w)$ varying $b$; then
$\Delta_i\Delta_wu$ is independent of $c$, and $(a,i,w)$ at
$c=0$ kills it. This includes empty $Z$.

With one edge $xy$, put $H=\eta+xy+E_1(Z)$.
Use first \eqref{eq:affoneintegrate} and then the original triangles
$(a,x,z)$ and $(a,z,w)$ at $c=0$. They give, for distinct $z,w\in Z$,
\[
\begin{gathered}
 \Delta_x\Delta_zu=y(1+c),\qquad
 \Delta_y\Delta_zu=x(1+c),\qquad
 \Delta_z\Delta_wu=1+c,\\
 \Delta_c\Delta_xu=y(\eta+E_1(Z)),\qquad
 \Delta_c\Delta_zu=\eta+xy+E_1(Z-z).
\end{gathered}
\]
Integration gives, for a bit $\delta$,
\begin{equation}\label{eq:affine-last-u}
 u=\delta xy+xyE_1(Z)+E_2(Z)
       +c\{\eta xy+\eta E_1(Z)+xyE_1(Z)+E_2(Z)\},
\end{equation}
up to affine terms, once all unused-coordinate couplings have
been removed. We verify that last point explicitly.
For unused $w$, $(a,c,w)$ varying $b$ kills
$\Delta_c\Delta_wu$, and $(a,z,w)$ at $c=0$ kills
$\Delta_z\Delta_wu$ for $z\in Z$.
The triangles $(a,x,w)$ at $c=0,y=1$ and $(a,y,w)$ at $c=0,x=1$
kill the corresponding partner-one mixed Hessians.
At $c=0$, the triangle $(x,y,w)$ before and after adjoining $a$
changes only its $xy$ entry, since
$\Delta_x\Delta_yD=1$ and the other two $D$ entries are zero.
It forces the partner-zero mixed Hessians to vanish as well.
Independence of $c$ then kills each whole mixed function.
The remaining $xy$ coefficient is the constant bit $\delta$ in
\eqref{eq:affine-last-u}; no outside-dependent coefficient remains.

Every occurrence of $x,y$ in $D,u$ is through $xy$. Replacing
that product by one coordinate $p$ lowers the component to degree
at most three: even $cxyz$ becomes $cpz$.
The collapsed function is an RES because it is the actual face
$x=1$, with $y$ renamed $p$. Cubic lifting and
Proposition~\ref{prop:and} lift its AND expansion.
All branches have now been isolated and lifted.
Together with the constant cases, this proves
Theorem~\ref{thm:rankzero}.

\end{document}